\documentclass[aps,prl,reprint,10pt,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,xcolor}
\definecolor{linkblue}{HTML}{13578A}
\allowdisplaybreaks[1]
\usepackage{mathtools}
\usepackage{amsthm}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,hypertexnames=false,bookmarksnumbered=true,pdftitle={Entropy Stability and Selection of Boltzmann Trajectories for Deterministic Hard Spheres},pdfauthor={Jiaxu Wen}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\BL}{BL}
\DeclareMathOperator{\Bol}{Bol}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Lip}{Lip}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\sF}{\mathsf{F}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}

\begin{document}

\title{Entropy Stability and Selection of Boltzmann Trajectories for Deterministic Hard Spheres}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Version 1.0.0, 2 January 2027}

\begin{abstract}
How much change of initial preparation alters a deterministic gas's future? For $N$ elastic hard spheres in $\RR^3$ on any compact regular Boltzmann interval with $N\eps_N^2\to 1$, nonoverlap conditioning gives speed-$N$ exponential decay to any fixed bounded-Lipschitz empirical deviation; hence the kinetic path persists under every symmetric preparation with $H(\sF_N\mid P_N)=o(N)$. For random macrostates drawn from a prior $\Pi$ on a compact regular family via a separately normalized mixture $Q_N$, $o(N)$ entropy can shift weights to attain any law on $\supp\Pi$ but cannot switch orbits: one initial draw selects a single Boltzmann trajectory on $[0,T]$, and, for convergent initial empirical laws, every fixed-$k$ simultaneous marginal converges in total variation uniformly in time. A variational formula gives the least specific entropy forcing an event at positive frequency with fixed initial law, proving at least linear (possibly infinite) total entropy cost to force a fixed positive fraction of runs a fixed distance from the orbit set. The proof obtains positive-fraction centered bounds uniformly over moving branches via opposite-side deletion, first-dangerous-cut resummation, ordered mature collisions, and block sampling.
\end{abstract}

\maketitle

\section{Introduction}

How much change of initial preparation changes a deterministic gas's future? Lanford~\cite{Lanford} established the short-time hard-sphere limit. Deng, Hani, and Ma~\cite{DHM} (Theorem~1) treated a grand-canonical gas on compact regular Boltzmann intervals. Their Remark~1.5(2) asks about extending the long-time theory beyond initially factorized data. We consider a prescribed number $N$ of elastic hard spheres in $\RR^3$, with diameter $\eps_N$ such that $N\eps_N^2\to1$. Realistic preparations carry correlations or macrostate uncertainty. By binary data processing for $H(\sF_N\mid P_N)=\int\log(d\sF_N/dP_N)\,d\sF_N$,
\begin{equation}
\sF_N(B_N)\log\frac{1}{P_N(B_N)}\le H(\sF_N\mid P_N)+\log 2.
\label{e:bin}
\end{equation}
Subexponential tails fail against $o(N)$ biasing (mass $e^{-\sqrt{N}}$ costs $\sqrt{N}$); stability under all symmetric $o(N)$ preparations holds iff every fixed deviation obeys $P_N(B_N)\le e^{-cN}$ ($c>0$).

For random macrostates from $\Pi$ on a compact regular family $\cK$ via $Q_N=\int_{\cK}P_{N,f}\,\Pi(df)$ (Fig.~\ref{f:sel}), $o(N)$ entropy can shift weights ($\le\log 2$ isolates one of two equal branches) to realize any law on $\supp\Pi$, but cannot switch orbits or push a fraction $\alpha>0$ off the manifold (asymptotic cost per particle $\ge\alpha c_\delta$, possibly $+\infty$).

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{Selection.pdf}
\caption{Trajectory selection and entropy cost (schematic). (a)~Distinct regular Boltzmann orbits $t\mapsto S_t f$ on $[0,T]$, each inside a narrow schematic tube tracking the same initial draw $f\in\cK$ chosen at $t=0$. (b)~Changing weights between two branches in $\supp\Pi$ (bounded entropy for fixed positive prior weights) versus leaving the union of tubes at positive fraction $\alpha>0$ ($\liminf H/N\ge\alpha c_\delta$, possibly $+\infty$).}
\label{f:sel}
\end{figure*}

Two barriers govern $[0,T]$: speed-$N$ tails require centered bounds up to $0\le h\le\rho N$ ($\rho$ chosen after accuracy $A$), and mixture stability cannot follow from pointwise rates because $o(N)$ preparations can track moving $f_N\to f_*$. Sections~\ref{s:setup} and~\ref{s:cost} state the results, Secs.~\ref{s:cent}--\ref{s:unif} give the proof ideas, and Sec.~\ref{s:scope} compares prior work and scope; complete proofs appear verbatim in the accompanying proof supplement (Secs.~1--9, Supplements~1--6).

\section{Dynamics, Regularity, and Main Theorems}
\label{s:setup}

\subsection{Whole-space dynamics and regularity}

Let $z=(x,v)\in\RR^3\times\RR^3$ and $\cD_I=\{|x_i-x_j|>\eps,\ i\neq j\}$ (writing $\cD_N=\cD_{[N]}$). The flow $\Phi^I$ alternates free flights with elastic reflection $v'=v+(g\cdot n)n$, $w'=w-(g\cdot n)n$ ($g=w-v$, unit normal $n$ from center $1$ to $2$). Incoming traces enter flow identities; outgoing traces define c\`adl\`ag empirical paths (differing by $\le 4/N$ in $d_{\BL}$). By Ref.~\cite{DHM} (Definition~1.1, Proposition~1.2), off a null set $\Phi^I$ is reversible, volume- and energy-preserving, with finitely many regular binary impacts on compact intervals.

With surface measure $dn$ on $S^2$, $Q(f,f)(x,v)=\int_{\RR^3\times S^2}(g\cdot n)_+\allowbreak[f(x,v')f(x,w')-f(x,v)f(x,w)]\,dw\,dn$. Fix a probability density $f_0\ge 0$ and compact regular interval $[0,T]$ ($f\ge 0$, $f,\nabla_x f$ continuous):
\begin{align}
f_t(x+tv,v)&=f_0(x,v) \nonumber\\
&\quad+\int_0^t Q(f_s,f_s)(x+sv,v)\,ds.
\label{e:mild}
\end{align}
Under the whole-space hypotheses of Ref.~\cite{DHM} (Definitions~1.1, 1.4, Theorem~1 Eqs.~(1.15)--(1.17), Remark~1.5(2)), assume $\beta>0$ with
\begin{align}
\sup_{0\le t\le T}\|e^{2\beta|v|^2}f_t\|_\infty&<\infty, \\
\|f_0\|_{\Bol_{2\beta}}+\|\nabla_x f_0\|_{\Bol_{2\beta}}&<\infty, \label{e:r2}
\end{align}
where $\|u\|_{\Bol_b}=\sum_{k\in\ZZ^3}\sup_{|x-k|\le\sqrt{3},\,v}\allowbreak e^{b|v|^2}|u(x,v)|$. By Ref.~\cite{DHM} (Eq.~(1.29), Appendix~A), $f_t,\nabla_x f_t$ keep bounded lattice norms on $[0,T]$, yielding unit mass, constant energy, and $L^1(\RR^6)$ continuity. At prescribed count $N$ with $N\eps_N^2\to 1$ ($\eps=\eps_N$, no rate required), set $Z_N=\int_{\cD_N}f_0^{\otimes N}$, $P_N=Z_N^{-1}\one_{\cD_N}f_0^{\otimes N}$, and $\mu_N(t)=N^{-1}\sum_{i=1}^N\delta_{\Phi_t^{[N]}(Z)_i}$. Use $d_{\BL}$ on $E=\cP(\RR^6)$ ($|\varphi|\le 1$, $\Lip(\varphi)\le 1$) and $D_\infty(x,y)=\sup_{t\le T}d_{\BL}(x(t),y(t))$. Finite $H(\sF_N\mid P_N)$ ensures absolute continuity, hence almost-sure legality and regularity.

\subsection{Main theorems}

\begin{theorem}[Fixed initial profile]
\label{t:fix}
Assume~\eqref{e:mild}--\eqref{e:r2} on $[0,T]$ and $N\eps_N^2\to 1$ (no rate required). For each $\delta>0$ there is $c_{\delta,T}>0$ such that for large $N$, $P_N(B_N)\le e^{-c_{\delta,T}N}$ where $B_N=\{\sup_{t\le T}d_{\BL}(\mu_N(t),f_t\,dx\,dv)>\delta\}$. Hence every legal symmetric $\sF_N$ with $H(\sF_N\mid P_N)=o(N)$ obeys $\sF_N(B_N)\to 0$.
\end{theorem}

Conversely (supplement, Sec.~9.3), $o(N)$ stability is equivalent to speed-$N$ tails on dense times and weak-generating tests $0\le\phi\le 1$ and their complements, and to $\limsup_N B_{N,h_N}^{1/h_N}\le f_t(\phi)$ for all $h_N\to\infty$, $h_N=o(N)$ ($B_{N,h}$ the distinct $h$-tuple mean of $\phi^{\otimes h}$).

Let $\cK\subset L^1(\RR^6)$ be compact with a common regular $[0,T]$ where~\eqref{e:mild}--\eqref{e:r2} hold with common $\beta$ and respective bounds $A_0,B_0$ ($S_t f$ the solution from $f$). For any prior $\Pi\in\cP(\cK)$, \emph{first} normalize at each $f$ and \emph{then} mix: $P_{N,f}=Z_{N,f}^{-1}\one_{\cD_N}f^{\otimes N}$, $Q_N=\int_{\cK}P_{N,f}\,\Pi(df)$ (conditioning after mixing can distort $\Pi$). Write $\sF_{N,t}^{(k)}$ for the simultaneous $k$-particle marginal at $t$, and $\|\cdot\|_{\TV}$ for variation norm dual to measurable $|\varphi|\le 1$ ($L^1$ on densities).

\begin{theorem}[Random preparations and simultaneous TV]
\label{t:mix}
Let $\cK,\Pi,Q_N$ be as above with $N\eps_N^2\to 1$, and let $\sF_N$ be legal and symmetric with $H(\sF_N\mid Q_N)=o(N)$.
\begin{enumerate}
\item[(i)] \emph{Single-draw selection.} If $(\mu_N(0))_\#\sF_N\Rightarrow\Pi$, then with $U\sim\Pi$,
\begin{equation}
(\mu_N(0),\mu_N(\cdot))\Longrightarrow(U,SU)
\label{e:jlim}
\end{equation}
in $E\times D([0,T];E)_{J_1}$ (outgoing traces, $d_{\BL}$); a measurable estimator $\widehat{f}_N$ from $\mu_N(0)$ alone obeys $D_\infty(\mu_N,S\widehat{f}_N)\to 0$ in $\sF_N$-probability.
\item[(ii)] \emph{Attainable laws.} Dropping the initial-law constraint, the attainable subsequential weak path limits over all such preparations of $\mu_N(\cdot)$ are exactly $\{S_\#\nu:\nu\in\cP(\supp\Pi)\}$; when $(\mu_N(0))_\#\sF_N\Rightarrow\nu$,~(i) and~(iii) hold with $\nu$ for $\Pi$.
\item[(iii)] \emph{Uniform simultaneous TV.} Under $(\mu_N(0))_\#\sF_N\Rightarrow\Pi$, for every fixed $k\ge 1$,
\begin{multline}
\lim_{N\to\infty}\sup_{0\le t\le T}
\Bigl\|\sF_{N,t}^{(k)}\\
-\int_{\cK}(S_t f)^{\otimes k}\,\Pi(df)\Bigr\|_{\TV}=0.
\label{e:tv}
\end{multline}
\end{enumerate}
\end{theorem}

Setting $\Pi=\delta_{f_0}$ upgrades Theorem~\ref{t:fix} to uniform TV on fixed simultaneous marginals: empirical paths converge in weak $d_{\BL}$ (atomic measures cannot approach smooth densities in TV), whereas~\eqref{e:tv} gives full variation norm for arbitrary $N$-dependent measurable $k$-tuple tests.

\section{Positive-Fraction Centered Hierarchy}
\label{s:cent}

\subsection{Centering, initial exclusion, and order of limits}

Use the auxiliary legal grand ensemble at integer activity $N$ (Ref.~\cite{DHM}, Definition~1.3 with activity $N$, $a_N=N\eps^2\to 1$): sector $m$ has weight $N^m\one_{\cD_m}f^{\otimes m}/m!$, count $M$, and ordered factorial measure $F_{R,f}(s)$ divided by $N^{|R|}$ ($F_{\varnothing,f}=1$). With $f_I=\prod_{i\in I}(S_s f)(z_i)$, centering and subset inversion on $\cD_R$ read
\begin{align}
E_{R,f}&=\one_{\cD_R}\sum_{I\subseteq R}(-1)^{|R\setminus I|}f_{R\setminus I}F_{I,f}, \nonumber\\
F_{R,f}&=\one_{\cD_R}\sum_{I\subseteq R}f_{R\setminus I}E_{I,f}.
\label{e:cent}
\end{align}

\begin{proposition}[Uniform positive-fraction estimate]
\label{p:cent}
Fix $t\in(0,T]$. For every $A>0$ there exist $\rho>0$, $C_A<\infty$, and $N_0$---uniform over $f\in\cK$---such that for all $N\ge N_0$ and $0\le h\le\rho N$,
\begin{equation}
\sup_{f\in\cK}\|E_{[h],f}(t)\|_{\TV}\le C_A e^{-Ah}.
\label{e:pcent}
\end{equation}
\end{proposition}

Crucially, $\rho>0$ is chosen \emph{after} $A$ (at fixed $t$), then $N\ge N_0$. Fixed powers $h\le N^\lambda$ ($\lambda<1$) miss speed-$N$ rates: mass $e^{-N^\xi}$ ($\lambda<\xi<1$) on a displaced state shifts $E_h$ by $\le 2^{h+1}e^{-N^\xi}$ through $N^\lambda$ yet costs $O(N^\xi)=o(N)$. On legal arrays at $t=0$, inserting $h$ particles gives $E_{R,f}(0)=(-1)^h f_{0,R}\,\PP\{\text{all }h\text{ balls hit}\}$; greedy packing keeps $\ge h/125$ disjoint balls (each $\le 2C\eps$), yielding $|E_{h,f}(0)|\le(C\eps^{1/125})^h f^{\otimes h}$. Insertion and centered families relate to Ref.~\cite{RP} (Secs.~1, 3--6) for radial potentials; hard-sphere reflection needs the tools below.

\subsection{Signed deletion at impact and three scales}

On $[a,b]$ with late roots $R$ and early legal $Y=R\sqcup B$, set $d_R(Y;H)=\sum_{C\subseteq B}(-1)^{|B|-|C|}\allowbreak H((\Phi^{R\cup C}Z_{R\cup C})_R)$ (weight $N^{|B|}/|B|!$). Recursive jump differences at impacts of an extra $j$ with isolated root chains delete $j$ in both gain and loss; telescoping yields $\sum_{\sigma\in\mathfrak{S}_B}G_{R\sigma}(a)=d_R(R\cup B;H)$. Backwards, this gives an insertion chart with flux $a_N(g\cdot n)_+\,ds\,dn\,dw$: sign $+$ places the child at $x+\eps n$ with inverse reflection, sign $-$ at $x-\eps n$ unchanged, both separating with no late-side flight. Were loss a straight transit ($2\eps(g\cdot n)/|g|^2$) inside a single-birth cell ($\Delta=b/J$), extensive births $n\asymp\rho N$ would force $J\gtrsim N$ ($\Delta/\eps\to 0$), killing loss flux by $(\Delta|g|/(2\eps))^2\to 0$ while gain keeps $O(b)$ mass; opposite-side deletion preserves both signs at every mesh.

Forward, wiring $R$ into one mandatory block and extras into optional singletons gives a token chart ($\le 3^{|B|}$ branches connecting all labels to $R$). Removing blocks at size $K$ yields the \emph{positive stopping lemma} (supplement, Sec.~2.2): for $|H|\le 1$, $|R|<K$,
\begin{multline}
\Bigl|B(W)-\sum_{\substack{R\subseteq Y\subseteq W\\ |Y|<K}}d_R(Y;H)\Bigr|\\
\le 2\one_{G_K(W)}+\sum_{\substack{R\subseteq Y\subseteq W\\ K\le|Y|\le 2K-2}}J_{R,Y}(Z_Y),
\label{e:stop}
\end{multline}
with removal indicator $G_K(W)$ and $J_{R,Y}\le |Y|2^{|Y|}$ on connected prefixes; grouping through $2K=2\lfloor kN\rfloor$ bounds norms by $\exp\{Ck\log(e/k)N+o(N)\}$.

Three $N$-independent scales enter: $L$ centering \emph{layers} ($b=t/L$), \emph{stopping segments} ($d$, rank caps), and \emph{observation cells} ($\tau$, no birth cap). Subtracted slots split as $f_{\mathrm{top}}=G+r_*$, with $G$ the free one-root sum ($\le D$ lives, speeds $\le V$, no internal defects, cell eligibility $u>0$; $\|r_*\|_{\Bol_c}\le\gamma$ for large $D,V$ then $N$). Clean roots ending on independent leaves, meeting $G$, and avoiding all touches cancel by flipping physical and subtracted tags; capping the \emph{sum} of physical and reference ranks preserves total size $p$ and rank indicators. With layer roots $H=\sum h_j$, top roots $h_0$, defect lives $m_*$, small sources $i,r_*'$, and failures $e_*$, ownership gives $H\le L h_0+L^2 m_*+L(i+r_*'+e_*)$, and each centered top tree carries a mark.

\section{Dangerous Cuts, Mature Collisions, and Closure}
\label{s:cuts}

Merging two independently translated groups at first touch fixes their relative translation with volume $\eps^2|(v_i-v_j)\cdot n|\,ds\,dn$, integrating flight time rather than collision count. On $S\le Rp$, Cauchy--Schwarz bounds any restriction by $C_{L,R}^p d^m$ ($d^m$ for terminal decrement $m$) times the square root of its probability under a rate-$p$ Poisson birth clock (uniform parent, Gaussian velocity, uniform normal).

\subsection{First dangerous cut and repeated trials}

Fresh rays start at contact: a sphere at $3\eps$ is hit in time $O(\eps)$ on an open mark set of diameter-independent flux. We thus split $\Sigma_p$ at fixed $p$ \emph{before} cancellation into the dangerous-cut event $\cB$ and $\cB^c$. On the uncolored array $X$ at a cell's late end, run a $\tau$-trial with interacting $I\subseteq X$ and free $X\setminus I$, recording an old name if its group touches another old group. Success means $\ge a\tau p$ old names, $\le C_0\tau p$ births, $\sum|w|^2\le Rp$; a cut is \emph{dangerous} if $\sum_X|v|^2\le Rp$ and $\max_I\PP(\text{success})>e^{-B_0\tau p}$ (flip-invariant). On $\cB^c$, after cancellation and discarding high-birth or repeated-draw cells, $c_1 p$ early-defect blocks (age $<\zeta\tau$) force $\ge c_1/(4C_0\tau)$ nondangerous cells to succeed, costing $\le 2^{t/\tau+1}e^{-B_0 c_1 p/(4C_0)}$.

On $\cB$, split only at the \emph{earliest dangerous cut} (pivot): slot symmetry of the lower input resums upper deletions into $d_R$ \emph{before} absolute values, avoiding $e^{O(p/\tau)}$. Group pivot coordinates into \emph{units} (physical singletons and reference trees, size $\le D$). Fixing witnessing $I$, repeat the $\tau$-trial $J=\lfloor\theta/\tau\rfloor$ times ($\tau<\theta/2$), growing a forest of interunit touches until $\lambda p$ old members are used. Pruning used-unit, repeated, and internal-reference draws (via $u$) gives probability $\ge e^{-(B_0+2)\theta p}$ for (I)~$\ge\lambda p/(2D)$ joins or (II)~$\ge a\theta p/8$ \emph{charged} joins (meeting a drawn unit, gaining $\sqrt{\tau}$). Integrating \emph{one} joint forest across all trials (keeping pivot offsets on resets) and paying remaining forward rank $(n-k)_+$ yields $(p/N)^{k+(n-k)_+-n}\le 1$, giving (up to $C_*^p e^{(B_0+2)\theta p}$ and root-free $N$)
\begin{align}
&z^{-\lambda p/(2D)}\exp\bigl[C_* p(\theta+\eps)z\bigr], \nonumber\\
&z^{-a\theta p/8}\exp\bigl[C_* p(\theta+\theta\sqrt{\tau}\,z+\eps z)\bigr],
\end{align}
with $C_*$ independent of $\theta,\tau,u,N$; setting $z=\theta^{-1/2}$, then $z=\tau^{-1/4}$, then $N$ large defeats any base.

\subsection{Ordered mature collisions and closure}

On $\cB^c$ after cancellation, discard rare fractions of large energy, $G$-failures, degenerate launches, final $\zeta$-strips, early defects, and large subtrees (hook-length $n!/\prod_v t_v$). For $h_0\le\eta p$, $H>\nu p$, ownership yields $k\ge c_2 p$ disjoint bounded blocks with external first defects at age $a\ge a_0=\zeta\tau$; for $h\ge\eta p$ in centered lists, whole top trees serve directly. In increments $g=un+y$ ($y\perp n$), hide both plus outputs and the new minus side so hidden branches exert no forces before reveal. On the retained compact gates $|u|,|y|$ are bounded away from zero. For the new plus branch at age $a\ge a_0$, $R'=(a^2|y|^2+\eps^2)^{1/2}$ gives $|y|\,d|y|=R'\,dR'/a^2$ and bounded 3D density $C/(a^2 R')\le C_{a_0}$, recovering radial velocity integration lost in solid-angle bounds; continuing plus, minus, and whole tops also have bounded densities. Revealing blocks chronologically at first external touch against the bath extended \emph{ignoring} hidden paths keeps the unconditioned product; summing pair fluxes before guessing order bounds next-release measure by $\xi(ds)=Cp^2\eps^2\,ds+Cp\eps^3\sum_l\delta_{s_l}(ds)$, giving over $\ge\lceil k/2\rceil$ releases (up to $C^p$)
\begin{equation}
z^{-k/2}\exp\bigl\{Cz(p^2\eps^2+p^2\eps^3)\bigr\}.
\label{e:mat}
\end{equation}
Choosing $z$ large and $p/N\le\rho_0$ small in~\eqref{e:mat} beats any exponential.

Parameters close without circularity: fix $t,A$; choose $L$, $\nu,\eta$ ($L\eta<\nu/2$, $A\eta<1$), $d$, $R,\gamma,D,V$, discard gates, $c_0,c_1$, $C_0,a,B_0,\lambda,\theta,\tau,u$, then $z,\rho_0$. Across segments, nested ranks $k_{j+1}=k_j^4$, $K_j=\lfloor k_j N\rfloor$, $U_j=\lfloor k_j^2 N\rfloor$ apply~\eqref{e:stop} to \emph{signed} lower approximants, propagating $\Delta_j\le e^{-K_j/2}$ through $U_j$ without trace norms; small $\rho$ proves Proposition~\ref{p:cent}.

For Theorem~\ref{t:fix}, inserting~\eqref{e:pcent} into~\eqref{e:cent} against $0\le\phi\le 1$ ($a=f_t(\phi)$) gives $\int\phi^{\otimes h}\,dF_h(t)\le C_A(a+e^{-A})^h$, yielding a grand tail $e^{-c_v N}$ for $e^{-A}<v/4$, $h=\lfloor N\min(\rho/2,v/4)\rfloor$. Conditioning on $M=N$ recovers $P_N$ at cost $-\log\PP_N(M=N)=O(\log N+N^2\eps^3)=o(N)$ for any $a_N\to 1$; lower tails use $1-\phi$. Between net times, conservation bounds the $P_N$-density at $u\in[0,T]$ by $C_T^N\prod_i Q(x_i)M_\beta(v_i)$; retiring both participants on each fresh impact bounds the $Q^{\otimes N}$-mass of $\ge m$ records on $E\le KN$ over duration $b$ by $(C_Q\eps_N^2 N^2\sqrt{K}\,b)^m/m!$, yielding super-exponential equicontinuity for every $a>0$:
\begin{multline}
\lim_{h\downarrow 0}\limsup_{N\to\infty}\frac{1}{N}\log P_N\Bigl(\\
\sup_{|s-t|\le h}d_{\BL}(\mu_N(s),\mu_N(t))>a\Bigr)=-\infty,
\label{e:mod}
\end{multline}
completing Theorem~\ref{t:fix} on a finite net.

\section{Moving-Branch Uniformity and Block Sampling}
\label{s:unif}

\subsection{Transported envelopes and net-estimator transfer}

Integrating Theorem~\ref{t:fix} over $\Pi$ fails for Theorem~\ref{t:mix}: even for a nonatomic prior on a compact family with pointwise speed-$N$ rates, an $o(N)$ preparation can track moving $f_j\to f_*$ (Supplement~5 Secs.~0, 5.2; Supplement~6 Sec.~1), shifting mass $1/2$ at $N=j^4$ to a rare branch (marker weight $j^{-2}$, prior $2^{-j}$) at cost $O(j)=o(N)$ with the same initial limit---realizable on hard-sphere initial spaces by changing only the readout.

For hard spheres, define \emph{one} spatial probability per branch, $q_f(x)\propto\sum_{k\in\ZZ^3}b_k(f)\,e^{-\sqrt{1+|x-k|^2}}$, from initial heights $b_k(f)$ for $|f|+|\nabla_x f|$ ($\|q_f\|_\infty\le C$, $\log q_f$ $1$-Lipschitz). Weighting $S_s f$ and difference quotients in~\eqref{e:mild} by $a(s)=3\beta/2-\beta s/(2T+2)$ yields $M(t)\le C+C\int_0^t(t-s)^{-1/2}M(s)\,ds$; iterating once and Gronwall give uniformly on $\cK\times[0,T]$,
\begin{equation}
|S_s f(x,v)|+|\nabla_x S_s f(x,v)|\le C q_f(x)e^{-\beta|v|^2},
\label{e:env}
\end{equation}
without an integrable supremum over $\cK$. Symmetrizing against $(1+|v|^2)\operatorname{sgn}(S_s f-S_s\tilde{f})$ gives $\sup_{s\le T}\int(1+|v|^2)|S_s f-S_s\tilde{f}|\le e^{CT}\int(1+|v|^2)|f-\tilde{f}|$, making $S:\cK\to C([0,T];E)$ uniformly continuous (modulus $\omega$).

Tracing $q_f$ through Secs.~\ref{s:cent}--\ref{s:cuts} gives uniform residual decay $\sup_{f,\text{layer},x,v}e^{c|v|^2}|r_*|/q_f\le\gamma$ and common constants in Proposition~\ref{p:cent}, count conditioning, and~\eqref{e:mod} (Supplement~5 Secs.~3--4). Compact coverings of $\{S_t f:f\in\cK\}$ at net times yield $c_r>0$ with
\begin{equation}
\sup_{f\in\cK}P_{N,f}\bigl(D_\infty(\mu_N,Sf)>r\bigr)\le e^{-c_r N}.
\label{e:uexp}
\end{equation}
Let $\widehat{f}_N$ minimize $d_{\BL}(\mu_N(0),f)$ on an $\eta_N$-net of $\cK$ ($\eta_N\downarrow 0$). Integrating $\{D_\infty(\mu_N,S\widehat{f}_N)>r+\omega(2r+\eta_N)\}$ over $\Pi$ and applying~\eqref{e:bin} bounds its $\sF_N$-probability by $[H(\sF_N\mid Q_N)+\log 2]/(c_r N)$, bypassing disintegration against the shifted branch law; $N\to\infty$ then $r\downarrow 0$ yields~\eqref{e:jlim}. Without the initial-law constraint, this on $\supp\Pi$ confines limits to $\{S_\#\nu:\nu\in\cP(\supp\Pi)\}$; smoothing discrete weights onto shrinking $\Pi$-balls attains every $\nu$ at $o(N)$ entropy.

\subsection{Block sampling and free-flight pullback}

Weak $d_{\BL}$ misses arbitrary measurable $k$-particle tests $0\le\phi\le 1$. Fix $k\ge 1$, $s\in(0,T]$, set $a=\int\phi\,d(S_s f)^{\otimes k}$, and integrate $\phi^{\otimes m}$ over $m=\lfloor\eta N\rfloor$ disjoint $k$-blocks ($h=km\le\rho N$) in~\eqref{e:cent}. Bounding each $E_{I,f}$ in TV via~\eqref{e:pcent} \emph{before} dropping legality gives
\begin{equation}
\int\phi^{\otimes m}\,dF_{km,f}(s)\le C_A[a+(1+e^{-A})^k-1]^m.
\label{e:blk}
\end{equation}
For the distinct $k$-tuple average $U_{N,k,s}(\phi)$, excluding $l$ prior blocks removes $\le k^2 l N^{k-1}$ tuples; choosing $(1+e^{-A})^k-1<v/4$ and $\eta<\min(\rho/k,v/(4k^2))$ gives a uniform exponential tail independent of $f,\phi$ ($s=0$ uses independent blocks before conditioning and the subexponential normalization cost). Pulling $\phi$ at $t$ back along $k$ free flights $D_{t-s}(x,v)=(x+(t-s)v,v)$ to the nearest earlier grid point $s$, if $\le bN$ labels collide on $[s,t]$ (complement uniformly rare by the fresh-participant bound) averages differ by $\le kb$, while $\|(S_t f)^{\otimes k}-(D_{t-s}^{\otimes k})_\#(S_s f)^{\otimes k}\|_{\TV}\le Ck(t-s)$. Applying~\eqref{e:blk} on the grid gives
\begin{multline}
\sup_{\substack{f\in\cK,\,t\le T\\ 0\le\phi\le 1}}P_{N,f}\Bigl(\bigl|U_{N,k,t}(\phi)\\
-\langle\phi,(S_t f)^{\otimes k}\rangle\bigr|>v\Bigr)\le e^{-c_{k,v}N},
\end{multline}
with supremum \emph{outside} the probability. Lifting $\sF_N$ to $L_N=(d\sF_N/dQ_N)(Z)\,\Pi(df)P_{N,f}(dZ)$ with marginal $\pi_N$, Eq.~\eqref{e:bin} and exchangeability give $\sup_{t\le T}\|\sF_{N,t}^{(k)}-\int(S_t f)^{\otimes k}\,\pi_N(df)\|_{\TV}\le 2v+2[H(\sF_N\mid Q_N)+\log 2]/(c_{k,v}N)$; initial concentration forces $\pi_N\Rightarrow\Pi$, and $C([0,T];L^1)$ continuity from~\eqref{e:env} proves~\eqref{e:tv}.

\section{Conditional Event Costs at Fixed Initial Law}
\label{s:cost}

On a Polish $(E,d)$ with compact $K\subset E$ and continuous $g:K\to C([0,T];E)$ ($g(a)(0)=a$), let $Q_N$ carry c\`adl\`ag $Y_N$ and $X_N=Y_N(0)$ with $(X_N)_\#Q_N\Rightarrow\pi\in\cP(K)$, and let $B_N$ be measurable. For $m\ge 1$, take a finite $\pi$-continuity partition $\{C_{mi}\}$ (positive-mass diameters $\le 1/m$), $p_i=\pi(C_i)$, $b_{Ni}=-N^{-1}\log Q_N(B_N,X_N\in C_i)\in[0,\infty]$ ($0\cdot\infty=0$), $A_N(r,c)=\{u\in K:Q_N(B_N,d(X_N,u)<r)\ge e^{-cN}\}$, and $L_{mN}(\alpha)=\min\{\sum_i a_i b_{Ni}:0\le a_i\le p_i,\,\sum_i a_i=\alpha\}$ ($0<\alpha\le 1$).

\begin{proposition}[Variational costs and equivalence]
\label{p:var}
With permutation symmetry when $Q_N,X_N,B_N$ are symmetric (Supplement~5 Sec.~5; Supplement~6 Secs.~2--3):
\begin{enumerate}
\item[(a)] Over $F_N$ with $H(F_N\mid Q_N)=o(N)$ and $(X_N)_\#F_N\Rightarrow\pi$,
\begin{align}
M&:=\sup_{F_N}\limsup_{N\to\infty} F_N(B_N) \nonumber\\
&=\inf_{r,c>0}\limsup_{N\to\infty}\pi(A_N(r,c)).
\end{align}
\item[(b)] For $0<\alpha\le 1$, over $N_j\uparrow\infty$ and $F_j$ with $(X_{N_j})_\#F_j\Rightarrow\pi$ and $\liminf_j F_j(B_{N_j})\ge\alpha$,
\begin{align}
C(\alpha)&:=\inf_{N_j,F_j}\liminf_{j\to\infty}\frac{H(F_j\mid Q_{N_j})}{N_j} \nonumber\\
&=\sup_{m\ge 1}\liminf_{N\to\infty}L_{mN}(\alpha),
\label{e:C}
\end{align}
with $M=\max(\{0\}\cup\{\alpha\in(0,1]:C(\alpha)=0\})$; for the events $B_N=\{\min_{f\in K}D_\infty(Y_N,g(f))>\delta\}$, convergence under every $o(N)$ preparation preserving the limiting initial law to $g_\#\pi$ in $J_1$ holds iff $C(\alpha)>0$ for all $0<\alpha\le1$, $\delta>0$.
\item[(c)] For $Q_N=\int_K P_{N,f}\,\pi(df)$ with symmetric measurable kernels and readouts and uniform initial exponential concentration around $f$, convergence under all symmetric sublinear-entropy preparations preserving the limiting initial law to $g_\#\pi$ for \emph{all} $\pi\in\cP(K)$ is equivalent to $\sup_{f\in K}P_{N,f}(D_\infty(Y_N,g(f))>\delta)\le e^{-c_\delta N}$ for each $\delta>0$, and to tracking $g(f_N)$ in uniform distance in probability under every symmetric $R_N$ with $H(R_N\mid P_{N,f_N})=o(N)$ along every moving $f_N\in K$.
\end{enumerate}
\end{proposition}

In~\eqref{e:C}, data processing on the $k$-cell partition plus $\one_{B_N}$ gives $N^{-1}H(F\mid Q_N)\ge\sum_i F(B_N,X_N\in C_i)b_{Ni}-N^{-1}\log(2k)$, while affine breakpoints at subset sums of $\{p_i\}$ remove any left limit in $\alpha$; conversely, an optimizing $\{a_i\}$ gives $F_m=\sum_i[a_i Q_{N_m}(\cdot\mid B_{N_m},X\in C_i)+(p_i-a_i)Q_{N_m}(\cdot\mid X\in C_i)]$ at cost per particle at most $L_{mN_m}(\alpha)+o(1)$. Part~(c) uses $\frac{1}{2}\delta_{f_*}+\sum_{j\ge 1}2^{-j-1}\delta_{f_j}$.

For hard spheres with $X_N=\mu_N(0)$, $Y_N=\mu_N$, and $B_N=\{\min_{f\in\cK}D_\infty(\mu_N,Sf)>\delta\}$, Eq.~\eqref{e:uexp} gives $b_{Ni}\ge c_\delta$ on finite-price cells, hence
\begin{align}
C(\alpha)&\ge\alpha c_\delta>0, \nonumber\\
\sF_N(B_N)&\le\frac{H(\sF_N\mid Q_N)+\log 2}{Nc_\delta}.
\label{e:gcost}
\end{align}
Leaving the orbit set at fraction $\alpha>0$ thus costs \emph{at least} linear total entropy in $N$, with asymptotic cost per particle at least $\alpha c_\delta$, and possibly $+\infty$ when inaccessible. In a two-copy diagnostic (Supplement~6 Sec.~4), picking cell $C_i$ with weight $w_{Ni}=\sF_N(X_N\in C_i)$ and two conditionally independent runs given $X_N\in C_i$ keeps paths within $2\delta+\omega(2\delta+1/m)$ outside probability $2\sF_N(B_N)+\sum_{p_i=0}w_{Ni}$ without squaring weights; unlike shared-innovation copies~\cite{Ising2026} (Sec.~5), the two copies here share only an initial observation.

\section{Literature Comparison and Scope}
\label{s:scope}

Our setting builds directly on Deng, Hani, and Ma~\cite{DHM} (Theorem~1, Remark~1.5(2); rate~(1.18) is used separately in Supplements~1--2), upgrading whole-space convergence to positive-fraction centered bounds, speed-$N$ deviations, entropy stability, random-preparation selection, and uniform simultaneous TV. For short-time periodic gases, Bodineau, Gallagher, Saint-Raymond, and Simonella~\cite{BGSS2020} (Sec.~1.4, Eqs.~(1.4.1)--(1.4.7), Chapter~7; Sec.~5.3, Theorem~7) analyze fluctuating Boltzmann dynamics and path large deviations; we treat arbitrary compact regular intervals in $\RR^3$ without periodicity or short-time limits, obtaining speed-$N$ upper bounds and selected-event costs rather than a dynamical rate functional.

Insertion and centered families relate to Ref.~\cite{RP} (Secs.~1--6) for radial potentials, whereas hard-sphere reflection requires opposite-side deletion, positive stopping~\eqref{e:stop}, dangerous-cut trials, and radial integration. For mixtures, Biggins~\cite{Biggins2004} (Sec.~2 `exp-cty', Lemma~12, Theorem~5, Sec.~4) used a kernel condition along converging parameter sequences for a mixture large deviation principle (LDP), motivating our moving-branch test; Theorem~\ref{t:mix} needs only~\eqref{e:uexp}, not a conditional LDP. Mariani~\cite{Mariani2012} (Secs.~3--4, Proposition~4.1, Eqs.~(4.1)--(4.2)) links entropy to local-ball costs via $\Gamma$-convergence, whereas Proposition~\ref{p:var} optimizes arbitrary events at fixed initial law without a rate-function limit. Salins and Theewis~\cite{Salins2026} (Introduction, Definition~1.2) treat uniform LDPs for stochastic heat equations; here uniformity comes from deterministic hard-sphere bounds and~\eqref{e:env}.

Equation~\eqref{e:C} uses joint reference probabilities and yields the linear lower bound~\eqref{e:gcost}. Path convergence~\eqref{e:jlim} holds in weak $d_{\BL}$ Skorokhod $J_1$, not general path TV, and Eq.~\eqref{e:tv} governs simultaneous marginals rather than multi-time tagged trajectories. Under general regularity, Eq.~\eqref{e:tv} holds for \emph{fixed} $k\ge 1$, not growing $k_N\to\infty$. Supplements~1--4 further treat dilution-based labeled coupling and logarithmic orders~(1), signed collision balance versus diverging counts and reversal costs~(2), signed cumulant obstructions versus cutoff fluctuations~(3), and time-uniform power-order centered bounds $h\le\lceil N^\lambda\rceil$~(4).

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25888756/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25888756}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}